\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\ifdefined\CReviewPortableFonts
  \usepackage{txfonts}% Explicit offline rendering fallback; see ../BUILD.md.
\else
  \IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\IfFileExists{txfonts.sty}{\usepackage{txfonts}}{\usepackage{lmodern}}}% Original shared-style default.
\fi
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{
  pdftitle={Force identification from scalar mobility responses of one binary reporter},
  pdfauthor={Mark Gladden},
  pdfsubject={C134 / CXS61-08a}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\curl}{curl}
\DeclareMathOperator{\sym}{sym}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Torus}{\mathbb T}
\newcommand{\avg}[1]{\left\langle #1\right\rangle}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\Q}{\mathcal Q}
\newcommand{\Eenc}{\mathcal E}
\newcommand{\Ddec}{\mathcal R}
\newcommand{\jump}[1]{\left[#1\right]}
\title{Force identification from scalar mobility responses\\of one binary reporter}
\author{Mark Gladden\\
\small EQP AI, independent research laboratory\\
\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
A stationary occupation probability can hide a nonequilibrium current. We show that its responses to spatially patterned mobility changes can nevertheless identify a force field. The model is an overdamped diffusion on a calibrated flat torus, observed through one fixed binary reporter. The data are the complete second and third derivatives of its stationary mean with respect to scalar mobility, for arbitrary smooth spatial controls. On the two-dimensional torus with a stripe reporter, every smooth force in a $C^{3,\alpha}$ neighborhood of any constant oblique drift is uniquely determined against every smooth competitor. The baseline occupation need not be supplied. The Hessian determines a symmetric product of the stationary current and an adjoint gradient. The known reporter jump calibrates the full current at the interface, including its tangential component; differential compatibility then fixes the factors throughout the domain. The third response supplies current variations whose transverse high-frequency coefficient identifies the force. A complementary theorem recovers structured tangential references from the baseline mean and full Hessian even when every first response vanishes. Explicit obstructions distinguish these complete functionals from leading tensors, restricted spatial access, and fixed finite-amplitude protocols. The results establish exact identifiability with unlimited spatial resolution; a finite-data reconstruction and its noise stability remain open.
\end{abstract}
\vspace{0.8em}]

\section{Introduction}\label{sec:introduction}
A constant force on a periodic domain produces a uniform stationary density while sustaining a nonzero current. Passive stationary observations therefore need not reveal the force or the dissipation. Can controlled changes of the dynamics recover what a fixed readout hides? We ask this question for a particularly restricted detector: the stationary probability of one known event. The intervention is spatially varying scalar mobility, with the associated thermal diffusion changed consistently.

The answer is affirmative for a nonempty open class of planar forces. The complete mobility Hessian and third derivative at one background identify every smooth reference near a constant oblique drift against \emph{all} smooth competitors. The reference class is open in a stated coefficient topology; the competing force need not be nearby. The detector remains fixed, but the controls range over arbitrary smooth functions of all spatial coordinates. Thus the data consist of whole response functionals, acquired from many spatial interventions.

The mechanism is a calibration supplied by the binary reporter itself. Oscillatory controls recover a symmetric current--adjoint tensor in the interior. A known jump in the reporter produces a known jump in the tensor's normal derivative, which fixes the full current on the reporter interface. Divergence and gradient compatibility label and scale the factors globally. Applying the same argument to the third response recovers virtual current variations, and their transverse coefficient determines the force. Theorem~\ref{thm:open} states the open-class result; Theorem~\ref{thm:criterion} isolates its sufficient geometric condition.

\paragraph{Relation to response theory.}
Scalar kinetic perturbations already appear in Gao, Chun, and Horowitz's response bounds for driven diffusions~\cite{gao2024,gao2022}; response constraints for Markov networks are developed by Owen, Gingrich, and Horowitz~\cite{owen2020}. Basu et al. identify the kinetic information carried by second-order response~\cite{basu2015}, and Bao and Liang relate finite stationary responses to local currents and fluxes~\cite{bao2026}. More recent Langevin theories connect local componentwise responses to fluctuations, including frequency-resolved spectra~\cite{chun2026,kwon2026}. The question here is coefficient uniqueness for a continuum force under a common scalar mobility perturbation and one stationary binary mean. Bounds or identities for responses do not by themselves answer that inverse question.

\paragraph{Relation to inverse problems.}
Maes, Neto\v{c}n\'y, and Shergelashvili~\cite{maes2009} and Liu and Liu~\cite{liuliu2026} study stationary inverse questions for diffusions. Force inference from time-resolved trajectories uses a different observation resource; Frishman and Ronceray explicitly quantify information and finite-basis inference errors in that setting~\cite{frishman2020}. The closest architectural precedent for the present controls is hybrid imaging: Bal and Schotland recover spatial information by modulating a medium while retaining a fixed source--detector pair~\cite{bal2010}. Bal and Uhlmann reconstruct elliptic coefficients from known internal solution fields~\cite{baluhlmann2013}; Monard and Bal resolve internal-data ambiguities by differential compatibility~\cite{monard2012}; Kuchment and Steinhauer analyze symbols and linearized uniqueness in specified function spaces~\cite{kuchment2015}. Here the internal tensor must first be extracted from the restricted response map, and the binary source jump supplies its calibration. These shared methods and the different data maps should be kept distinct.

Sections~\ref{sec:tensors}--\ref{sec:uniqueness} prove the identification chain. Section~\ref{sec:complementary} gives equilibrium detection and two complementary reference classes. The counterexamples in Section~\ref{sec:limitations} explain why leading tensors, inaccessible coordinates, and fixed finite-amplitude observations provide less information. Numerical checks and the finite Lean companion support specific identities; the nonlinear uniqueness theorem rests on the analytic proofs.

\begin{figure*}[t]
\centering\includegraphics[width=\textwidth]{figures/observation_chain.pdf}
\caption{The binary interface calibrates both current components. (a) A periodic stripe reporter and a constant oblique reference, with schematic current arrows. The interface at $x=0$ is identified with $x=2\pi$. Using the same normal $n=e_x$ on both interfaces, the reporter jumps are $+1$ and $-1$. (b) The jump-normalized normal derivative of the inferred tensor is $M=\sym(j\otimes e_x)$. Its off-diagonal entry determines the tangential current even when the normal current vanishes. This is an algebraic calibration after exact response-to-tensor extraction, not an additional current measurement.}\label{fig:observation-chain}
\end{figure*}

\section{Model, data, and main result}\label{sec:model}
\subsection{A calibrated kinetic intervention}
Let $d\ge2$ and $\Torus^d=(\R/2\pi\Z)^d$, with normalized spatial mean
$\avg{f}=(2\pi)^{-d}\int_{\Torus^d}f(x)\,dx$. The reference diffusion tensor is $I$ and its absolute time scale is known. Temperature is uniform, $k_BT=1$, and all coordinates are even under time reversal. For a smooth periodic force $F$ and a smooth positive scalar control $c$, set
\begin{equation}\label{eq:model}
\begin{aligned}
L_{F,c}z&=\diver\{c(\nabla z-Fz)\},\\
L_{F,c}\rho_{F,c}&=0,\qquad \avg{\rho_{F,c}}=1.
\end{aligned}
\end{equation}
Uniform ellipticity on the compact connected torus gives a unique positive stationary density. The corresponding It\^o diffusion has drift $cF+\nabla c$ and noise coefficient $\sqrt{2c}\,I$. Thus the experiment changes mobility and thermal diffusion together, including the noise-induced drift. Multiplying the full generator by $c$ would define a different intervention.

Fix a known region $A$ with nonempty interior, nonempty complement interior, and nonempty smooth embedded boundary $\Gamma$, and observe only $O=1_A$. We call the connected components of $A$ and of its complement the reporter sectors. Write
\begin{equation}\label{eq:data}
\begin{gathered}
\Q_F(c)=\avg{O\rho_{F,c}},\qquad q_F=\Q_F(1),\\
G_F=D\Q_F(1),\quad H_F=D^2\Q_F(1),\\
T_F=D^3\Q_F(1).
\end{gathered}
\end{equation}
Derivatives are with respect to additive real smooth control directions. For any fixed finite collection of directions, sufficiently small amplitudes preserve $c>0$. Equality of $H$ or $T$ means equality on \emph{all} such directions. All state coordinates are accessible to the actuator, including coordinates absent from $O$.

These data require many intervention measurements and unbounded spatial resolution. The theorem does not replace these assumptions by finitely many response values. Global scaling leaves the stationary density unchanged, so $\Q_F(tc)=\Q_F(c)$ for $t>0$. Differentiation gives
\begin{equation}\label{eq:homogeneity}
G_F[h]=-H_F[1,h].
\end{equation}
The first response is therefore contained in the Hessian. A functional includes every mixed evaluation, whereas a prescribed choice of controls gives only one scalar entry.

At $c=1$, write $L=L_{F,1}$, suppress $F$ in the remaining notation, and put
\begin{equation}\label{eq:fields}
\begin{gathered}
\rho=\rho_{F,1},\qquad j=F\rho-\nabla\rho,\qquad \diver j=0,\\
(\Delta+F\cdot\nabla)u=O-q,\qquad b=\nabla u.
\end{gathered}
\end{equation}
An additive constant in $u$ is immaterial; we may fix $\avg{u}=0$. The source is compatible because $\avg{\rho(O-q)}=0$. The adjoint is globally $C^{1,\beta}$ for every $\beta<1$ and smooth up to each side of the reporter interface. Its higher derivatives may jump. The entropy-production rate in these conventions is
\begin{equation}\label{eq:sigma}
\sigma_F=\avg{\frac{|j|^2}{\rho}}.
\end{equation}

\subsection{An open planar class}
\begin{theorem}[Identification near oblique drift]\label{thm:open}
On $\Torus^2$, fix $A=\{0<x<\pi\}$. Let $F_0=(a,\gamma)$ with $a\gamma\ne0$, and let $0<\alpha<1$. There is $\varepsilon>0$ such that every smooth reference $F_*$ satisfying
\[
\norm{F_*-F_0}_{C^{3,\alpha}}<\varepsilon
\]
has the following property: for every smooth periodic force $F$,
\begin{equation}\label{eq:mainimplication}
H_F=H_{F_*},\qquad T_F=T_{F_*}
\quad\Longrightarrow\quad F=F_*.
\end{equation}
Consequently the stationary density, baseline occupation, current, and entropy-production rate are determined.
\end{theorem}

There is no closeness or geometric assumption on the competitor $F$. The radius is proved to exist; no numerical value is certified. The neighborhood is relative to smooth forces in the $C^{3,\alpha}$ topology and admits arbitrary small smooth perturbations of both force components. It does not require a factorized density, a constant current, or analyticity. Equality of $q_F$ is not an assumption.

The proof rests on a more general sufficient criterion, stated in Theorem~\ref{thm:criterion}. Its hypotheses can be checked at the explicit constant reference and persist under perturbation. This establishes the neighborhood independently of any numerical rank calculation or infinite-dimensional inverse-function theorem.

\paragraph{What is inferred.}
The proof uses $H$ to determine the internal tensor $S$, then the current $j$ and adjoint gradient $b$. The pair $(H,T)$ next determines a tensor $S_h$ for every fixed control $h$, and hence the current variation $v_h$. These inferred fields are intermediate mathematical quantities, not extra observations. The last step uses $j$ and all $v_h$ to identify $F$; solving the stationary equation then determines $\rho$, $q$, and $\sigma_F$.

\begin{table}[t]
\centering\small
\begin{tabularx}{\columnwidth}{@{}lX@{}}
\toprule
Data & Established identification statement\\
\midrule
$H$ & For every smooth force, $H=0$ iff $j=0$ (Proposition~\ref{prop:equilibrium}); no equilibrium potential is identified.\\[3pt]
$(H,T)$ & Force uniqueness for the planar open class (Theorem~\ref{thm:open}) and the sufficient criteria in Theorem~\ref{thm:criterion} and Corollary~\ref{cor:higher}.\\[3pt]
$(q,H)$ & Force uniqueness for structured tangential references, even with $G=0$ (Theorem~\ref{thm:tangential}).\\
\bottomrule
\end{tabularx}
\caption{Ideal data and conclusions. Every force-uniqueness statement compares its admissible reference with all smooth competitors. Leading tensors and fixed finite-amplitude protocols have the separate limitations in Section~\ref{sec:limitations}.}\label{tab:results}
\end{table}

\section{Internal tensors from scalar responses}\label{sec:tensors}
For a fixed real control $h$, let $\eta_h$ be the zero-mean first density derivative and $v_h$ the derivative of the \emph{total controlled current}:
\begin{equation}\label{eq:responses}
\begin{aligned}
L\eta_h&=j\cdot\nabla h,\qquad \avg{\eta_h}=0,\\
v_h&=hj+F\eta_h-\nabla\eta_h,\qquad \diver v_h=0.
\end{aligned}
\end{equation}
With $u_h$ the corresponding derivative of the adjoint,
\begin{equation}\label{eq:adjointresponse}
(\Delta+F\cdot\nabla)u_h
=-G[h]-h(O-q)-b\cdot\nabla h.
\end{equation}
Differentiating stationarity and using the adjoint equation also gives
\begin{equation}\label{eq:firstsecond}
\begin{aligned}
G[h]&=-\avg{h\,j\cdot b},\\
H[h,h]&=-2\avg{h\,b\cdot(F\eta_h-\nabla\eta_h)}.
\end{aligned}
\end{equation}

\begin{lemma}[Response tensors]\label{lem:symbols}
Let $\psi$ be smooth with support strictly inside a reporter sector, let $\xi\in\Z^d\setminus\{0\}$, and put $\psi_N=\psi\cos(N\xi\cdot x)$. Then
\begin{equation}\label{eq:symbol}
\lim_{N\to\infty}H[\psi_N,\psi_N]
=\avg{\psi^2\frac{\xi^{\mathsf T}S\xi}{|\xi|^2}},
\qquad S=\sym(j\otimes b).
\end{equation}
For every fixed smooth $h$,
\begin{equation}\label{eq:variationsymbol}
\begin{aligned}
&\lim_{N\to\infty}\{T[h,\psi_N,\psi_N]+2H[h\psi_N,\psi_N]\}\\
&\hspace{2em}=\avg{\psi^2\frac{\xi^{\mathsf T}S_h\xi}{|\xi|^2}},\\
&S_h=\sym(v_h\otimes b+j\otimes\nabla u_h).
\end{aligned}
\end{equation}
Here $\sym(z\otimes w)=(zw^{\mathsf T}+wz^{\mathsf T})/2$.
\end{lemma}

The leading density response is
$\eta_{\psi_N}=\psi(j\cdot\xi)\sin(N\xi\cdot x)/(N|\xi|^2)
+O_{H^1}(N^{-1})$.
Its gradient has order one, which produces \eqref{eq:symbol} in the quadratic response. Localized squares and the directions $e_i,e_i+e_j$ determine every entry of $S$. This is an exact recovery of a field from a complete functional, not a claim that a few fixed controls determine that field.

The correction in \eqref{eq:variationsymbol} follows from \emph{relative} controls at background $c_e=1+eh$. The relevant Hessian is
\[
D^2\Q(c_e)[c_e\psi_N,c_e\psi_N].
\]
Its derivative at $e=0$ is the third response plus the two displayed Hessian terms. At background $c_e$, the principal tensor is $\sym(j_{c_e}\otimes\nabla u_{c_e})$: the scalar diffusion factors cancel between the symbol's numerator and denominator. Differentiating gives $S_h$. Keeping only the uncorrected entry $T[h,\psi_N,\psi_N]$ in this limit would recover a different tensor. This omission test concerns that formula, not the information in the complete third-response functional. Appendix~\ref{app:oscillatory} gives the fixed-model remainder estimates and the order of limits.

This conversion from modulated scalar data to internal products is the point of contact with hybrid imaging~\cite{bal2010,baluhlmann2013,kuchment2015}. Higher derivatives also enter coefficient inversion for other convection--diffusion equations~\cite{feizmohammadi2022}; those boundary observation maps are different from \eqref{eq:data}.

\section{Calibration at the binary interface}\label{sec:interface}
Orient a local unit normal $n$ from the minus side to the plus side of $\Gamma$, use the same normal on both sides, and write $\jump{z}=z_+-z_-$. The known reporter jump is $J=\jump O\in\{-1,1\}$.

\begin{proposition}[Current and response traces]\label{prop:interface}
For every smooth force in \eqref{eq:model}, in any dimension $d\ge2$,
\begin{equation}\label{eq:jumps}
\begin{aligned}
\jump{\partial_n S}&=J\sym(j\otimes n),\\
\jump{\partial_n S_h}&=J\sym((v_h-hj)\otimes n).
\end{aligned}
\end{equation}
Thus $H$ determines $j|_\Gamma$, and $(H,T)$ determines $v_h|_\Gamma$ for every fixed smooth $h$. No nonzero-current or nonzero-normal-flux condition is required for these trace statements.
\end{proposition}

\begin{proof}
The common traces of $u$ and $\nabla u$ imply that tangential derivatives of $\nabla u$ agree. Symmetry of the Hessian gives $\jump{\nabla^2u}=\lambda n\otimes n$. Taking the jump of \eqref{eq:fields}, with $F$ and $b$ continuous, yields $\lambda=J$. Hence $\jump{\partial_n b}=Jn$. Since $j$ is smooth, the first equation in \eqref{eq:jumps} follows.

The only discontinuous term on the right of \eqref{eq:adjointresponse} has jump $-hJ$. Therefore
$\jump{\partial_n\nabla u_h}=-hJn$.
The fields $v_h$ and $j$ are smooth. Differentiating $S_h$ on both sides gives the second equation in \eqref{eq:jumps}.
\end{proof}

For clarity, the algebraic inverse is explicit. Define
\begin{equation}\label{eq:decoder}
\Eenc_n(z)=\sym(z\otimes n),\qquad
\Ddec_n(M)=2Mn-(n^{\mathsf T}Mn)n .
\end{equation}
If $|n|=1$, then $\Ddec_n(\Eenc_n(z))=z$. Consequently, with the jump-normalized tensors
\begin{equation}\label{eq:normalizedtensors}
M=J^{-1}\jump{\partial_n S},\qquad
M_h=J^{-1}\jump{\partial_n S_h},
\end{equation}
the traces are
\begin{equation}\label{eq:traceinverse}
j=\Ddec_n(M),\qquad
v_h=\Ddec_n(M_h)+h\Ddec_n(M)\quad\hbox{on }\Gamma.
\end{equation}
The second correction, $+hj$, has a different origin from the Hessian correction in \eqref{eq:variationsymbol}. At a finite background $c$, the adjoint normal jump is $Jn/c$; differentiation of $1/c$ gives the subtraction in $v_h-hj$.

These are one-sided classical traces after exact tensor recovery. Curvature does not add a term to this first normal jump, because the common gradient trace cancels the coordinate connection terms. Transmission constraints for supplied nonsmooth fields are well established, for example in Briane's conductivity realizability analysis~\cite{briane2018}. Here the known source jump calibrates an unknown current in a tensor derived from the restricted observations. The trace identities alone do not identify the force in the interior.

\section{Planar compatibility and force uniqueness}\label{sec:uniqueness}
In two dimensions set $R(z_x,z_y)=(-z_y,z_x)$ and
$\curl z=\partial_xz_y-\partial_yz_x$. Within each reporter sector define
\begin{equation}\label{eq:kappa}
\begin{gathered}
g=j\cdot b,\qquad \delta=\diver b,\qquad \omega=\curl j,\\
W=\delta j+\omega Rb,\\
\kappa=g\,\curl W-\det(\nabla g,W).
\end{gathered}
\end{equation}
The last formula does not divide by $g$ and extends to each one-sided sector closure.

\begin{theorem}[A planar sufficient criterion]\label{thm:criterion}
Suppose the reference current $j_*$ never vanishes and $\kappa_*$ is nonzero on a dense subset of the reporter-sector interiors. Then \eqref{eq:mainimplication} holds for every smooth competitor. The reporter may be any region satisfying the assumptions of Section~\ref{sec:model}.
\end{theorem}

\subsection{Labeling the two factors}
Equality of $H$ gives equality of $S$. At points where $j$ and $b$ are independent, the quadratic polynomial
$z^{\mathsf T}Sz=(j\cdot z)(b\cdot z)$ determines their two lines, up to reciprocal scaling and interchange. The line assignment is locally constant on this regular set. We do not assume that the regular set is connected.

A swapped assignment would have the form
$j_2=b/\beta$, $b_2=\beta j$, with a smooth nonzero $\beta$ on a patch. Divergence-free $j_2$ and curl-free $b_2$ imply
\begin{equation}\label{eq:swapequations}
\begin{aligned}
b\cdot\nabla\log|\beta|&=\delta,\\
(j_y,-j_x)\cdot\nabla\log|\beta|&=-\omega.
\end{aligned}
\end{equation}
Where $g\ne0$, these two equations determine
\begin{equation}\label{eq:swapobstruction}
\nabla\log|\beta|=\frac{W}{g},\qquad
0=\curl(W/g)=\frac{\kappa}{g^2}.
\end{equation}
This is the usual compatibility requirement for a recovered logarithmic gradient. Monard and Bal use related curl constraints in planar internal-data reconstruction, especially Section~6.2 of Ref.~\cite{monard2012}; no new general integrability principle is asserted here.

The hypothesis on $\kappa$ also supplies the regular sets needed in this argument. If $g$ vanished on an open patch, both $g$ and $\nabla g$ would vanish there and so would $\kappa$. If $j$ and $b$ were parallel on an open patch, restrict to a nonempty part where $g\ne0$ and write $b=\beta j$. The actual divergence and gradient equations then imply \eqref{eq:swapequations}, again forcing $\kappa=0$. Both regular sets are therefore open and dense in each sector. Their intersection with the open dense set $\{\kappa\ne0\}$ is dense as well. Every hypothetical swapped open patch contains a point in this intersection, contradicting \eqref{eq:swapobstruction}. This excludes swaps locally without assuming that the regular set is connected.

\subsection{Fixing and continuing the scale}
On the independent-factor set the correct assignment gives $j_2=tj_1$ and $b_2=b_1/t$. Define
\[
t=\frac{j_2\cdot j_1}{|j_1|^2}
\]
on the whole torus. The reference current never vanishes, so this is smooth, and $j_2=tj_1$ extends by density. Compatibility gives, on the regular set,
\begin{equation}\label{eq:scalecompatibility}
j_1\cdot\nabla t=0,\qquad dt\wedge du_1=0.
\end{equation}
Where $g_1\ne0$, the second equation makes $\nabla t$ parallel to $b_1$ and the first forces that multiple to vanish. Hence $\nabla t=0$ densely and then everywhere. Connectedness makes $t$ one constant, which is nonzero because it is nonzero on the independent-factor set. No nonvanishing assumption has been imposed on the competitor current.

The interface formula fixes $j_2=j_1$ on the nonempty boundary. Since $j_1$ is nonzero there, $t=1$:
\begin{equation}\label{eq:equalfields}
j_2=j_1=j,\qquad b_2=b_1=b .
\end{equation}
Only $H$ has been used. In particular, equality of $q$ has not entered this argument. Equality of $j$ and $b$ alone is not yet force uniqueness: the unknown stationary density remains in $F=(j+\nabla\rho)/\rho$.

\subsection{Recovering virtual current responses}
For equal $H,T$, Lemma~\ref{lem:symbols} and \eqref{eq:equalfields} give
\begin{equation}\label{eq:tensorkernel}
\begin{gathered}
\sym(A_h\otimes b+j\otimes Z_h)=0,\\
A_h=v_{2,h}-v_{1,h},\\
Z_h=\nabla(u_{2,h}-u_{1,h}).
\end{gathered}
\end{equation}
At independent $j,b$, the algebraic kernel consists exactly of
$A_h=t_hj$, $Z_h=-t_hb$. This follows by comparing the $jj$, $bb$, and mixed coefficients in the basis formed by $j,b$. Extend $t_h=(A_h\cdot j)/|j|^2$ globally. Divergence-free $A_h$, gradient $Z_h$, and dense $j\cdot b\ne0$ force $t_h$ to be constant by the same argument as \eqref{eq:scalecompatibility}. The second interface identity gives $A_h=0$ on $\Gamma$, so $t_h=0$. Therefore
\begin{equation}\label{eq:equalresponses}
v_{2,h}=v_{1,h}\quad\hbox{for every smooth real }h.
\end{equation}
The proof infers these virtual fields from the scalar data; it does not add a current measurement.

\subsection{The remaining force coefficient}
For a smooth real amplitude $\chi$, let $h_N=\chi e^{iN\xi\cdot x}$, $Q=|\xi|^2$, $p=\chi(j\cdot\xi)$, and
$P_\xi=I-\xi\xi^{\mathsf T}/Q$. Complex controls abbreviate linear combinations of two real quadratures. The fixed-model oscillatory expansion gives
\begin{equation}\label{eq:forcecoefficient}
iNQe^{-iN\xi\cdot x}P_\xi(v_{h_N}-h_Nj)
\longrightarrow P_\xi(pF-\nabla p)
\end{equation}
in $L^2$; see Appendix~\ref{app:oscillatory}. The derivative term $-\nabla p$ is required.

Taking $\chi\equiv1$, equality of $j$ and every $v_h$ in \eqref{eq:forcecoefficient} implies
$(j\cdot\xi)P_\xi(F_2-F_1)=0$ for each integer direction. At every point with $j\ne0$, two nonparallel integer directions with nonzero current projections can be chosen. The force difference is parallel to both and hence zero. Countably many integer directions give simultaneous almost-everywhere identities; smoothness extends equality everywhere. This proves Theorem~\ref{thm:criterion}.

The order of operations matters. Tensor recovery first holds for each fixed $h$. Its exact fields then determine boundary traces and the current-response operator. Only afterward does the frequency of $h_N$ in \eqref{eq:forcecoefficient} increase. No simultaneous frequency/localization/noise estimate is being used.

\subsection{A strict margin at constant oblique drift}
For $F_0=j_0=(a,\gamma)$, $\rho_0=1$ and $q_0=1/2$. The adjoint depends only on $x$. Put $w=u_0'$ and $f=O-1/2$. Then
\begin{equation}\label{eq:obliqueode}
w'+aw=f,\qquad
f=\begin{cases}1/2,&0<x<\pi,\\-1/2,&\pi<x<2\pi.\end{cases}
\end{equation}
With $r=e^{-a\pi}$, the continuous periodic solution has
\begin{equation}\label{eq:obliqueformula}
\begin{aligned}
w(0)&=-\frac{1-r}{2a(1+r)},\\
w'(x)&=\frac{e^{-ax}}{1+r}\quad(0<x<\pi),\\
w'(x)&=-\frac{e^{-a(x-\pi)}}{1+r}\quad(\pi<x<2\pi).
\end{aligned}
\end{equation}
Direct substitution into \eqref{eq:kappa} yields
\begin{equation}\label{eq:obliquemargin}
\begin{aligned}
\kappa&=a\gamma\{ww''-(w')^2\}=-a\gamma fw',\\
|\kappa|&\ge
\frac{|a\gamma|e^{-|a|\pi}}{2(1+e^{-|a|\pi})}>0.
\end{aligned}
\end{equation}
The bound holds on both closed sectors, including zeros of $g=aw$. Every critical point of this adjoint is degenerate in two dimensions because $u_0$ is independent of $y$; the interface calibration does not require a Morse point.

The stationary density and current depend continuously on $F$, and the one-sided adjoint derivatives through order three do so in the stated topology. Appendix~\ref{app:regularity} gives a direct stripe argument. Thus the closed-sector margin in \eqref{eq:obliquemargin}, and the positive minimum of $|j_0|$, persist in a sufficiently small $C^{3,\alpha}$ neighborhood. Theorem~\ref{thm:criterion} then proves Theorem~\ref{thm:open}.

\section{Complementary results}\label{sec:complementary}
\subsection{The Hessian detects equilibrium}
\begin{proposition}\label{prop:equilibrium}
For the model of Section~\ref{sec:model}, with a nontrivial binary region,
$H\equiv0$ if and only if $j\equiv0$.
\end{proposition}
\begin{proof}
If $H=0$, \eqref{eq:symbol} gives $\sym(j\otimes b)=0$ in the sectors. Wherever $b\ne0$, contraction with $b$ gives $j=0$. The set $b\ne0$ is dense: otherwise $u$ would be constant on an open subset of a sector, contrary to $(\Delta+F\cdot\nabla)u=O-q$, whose right side is nonzero there because $0<q<1$. Continuity gives $j=0$ everywhere. Conversely, if $j=0$, the same $\rho$ is stationary for every $c>0$, so $\Q_F$ is constant.
\end{proof}
This detects vanishing dissipation but does not identify an equilibrium potential. Appendix~\ref{app:anisotropic} records the inherited extension to a known smooth positive-definite diffusion tensor.

\subsection{References invisible to every first response}
If $F=ve_y$ and the reporter depends only on $x$, then $\rho=1$ and $u=u(x)$, so $G[h]=0$ for every scalar texture even when $v\ne0$. The planar invariant in \eqref{eq:kappa} vanishes in this example. That failure does not establish nonidentifiability.

A complementary theorem uses subleading Hessian information. On $\Torus_x\times\Torus_y^m$, let $p(x),s(y)>0$ be smooth densities of mean one, and let $J(x,y)$ be a smooth nowhere-zero vector with $\diver_yJ=0$. The reference
\begin{equation}\label{eq:tangentialfamily}
F_*=\left(\frac{p'}p,\frac{J+\nabla_ys}{s}\right)
\end{equation}
has $\rho_*=ps$, $j_*=(0,pJ)$ and $G_*\equiv0$. For a half-circle stripe reporter, equality of $(q,H)$ with this reference identifies $F_*$ against every smooth competitor. Appendix~\ref{app:tangential} gives the statement and proof, including the current-derivative correction in the subleading coefficient. This distinct mechanism retains the full Hessian and uses the baseline mean; it is not an $H,T$ theorem on an open class.

\subsection{Higher-dimensional references}
\begin{corollary}\label{cor:higher}
Let $d\ge3$ and write $\alpha=j_*\cdot dx$. Suppose $j_*$ never vanishes, $\alpha\wedge d\alpha\ne0$ on a dense set of sector interiors, and $j_*\cdot\nabla u_*\ne0$ on a dense set. Then equality of $(H,T)$ identifies $F_*$ against every smooth competitor.
\end{corollary}
Indeed, a swapped factorization would make a nonzero scalar multiple of $j_*$ a gradient on an open patch, contradicting the Frobenius condition. Together with dense $j_*\cdot\nabla u_*\ne0$, this obstruction also makes factor independence dense. The scale argument of Section~\ref{sec:uniqueness} then applies in any dimension, with the interface fixing the constant. For the response kernel, if $z\perp\operatorname{span}\{j,b\}$, applying \eqref{eq:tensorkernel} to $z$ gives $b(A_h\cdot z)+j(Z_h\cdot z)=0$. Independence forces $A_h,Z_h$ into that span; the two-dimensional coefficient comparison then gives $A_h=t_hj$, $Z_h=-t_hb$. The second interface identity fixes this constant as before. The Frobenius obstruction is classical and appears explicitly in current realizability in Briane and Milton~\cite{brianemilton2015}. Appendix~\ref{app:higher} recalls a nonempty analytic family from the supplied research. No interior nondegenerate critical point is required for the corollary itself.

\section{Information and access limitations}\label{sec:limitations}
\subsection{A leading tensor does not identify dissipation}
On $\Torus^2$, let $\rho_\lambda(y)=1+\lambda\cos y$, $|\lambda|<1$, fix $J_0\ne0$, and set
\begin{equation}\label{eq:symboltwins}
F_\lambda=\frac{J_0+\rho_\lambda'}{\rho_\lambda}e_y.
\end{equation}
Every member has current $J_0e_y$, occupation $q=1/2$, and the same adjoint $u(x)$ for a half-circle stripe. Hence the entire first response and all localized leading Hessian symbols coincide. Nevertheless,
\begin{equation}\label{eq:differentdissipation}
\sigma_\lambda=\frac{J_0^2}{\sqrt{1-\lambda^2}}.
\end{equation}
This is an ambiguity of the \emph{reduced leading data}. It is not equality of the full Hessian, the third derivative, or the finite-amplitude response map. It explains why identifying $S$ is only an intermediate step. This family is contained in Theorem~\ref{thm:tangential}, with $p=1$, $s=\rho_\lambda$, and $J=J_0$. Since all its members have the same $q$, distinct members must have distinct full Hessians. The ambiguity is caused by discarding lower-order Hessian information.

\subsection{Spatial access and time calibration}
If the force is $ve_y$ but all allowed textures depend only on $x$, the $x$ process is autonomous and the reporter $O(x)$ has the same observations for every $v$. The baseline dissipation is $v^2$. This remains true for arbitrary protocols of those restricted controls. Access to hidden coordinates through actuation is therefore a material assumption.

Likewise, replacing a calibrated diffusion tensor $D$ by $rD$, $r>0$, multiplies every generator and current by $r$ while leaving all static probabilities unchanged. Entropy production is multiplied by $r$. A static inverse cannot infer an unknown absolute clock.

\subsection{Fixed finite protocols and unbounded forces}
For $F_v=ve_y$, fix finitely many smooth positive textures $c_\ell$, smooth conservative controls $V_\ell$, and bounded reporters $O_\ell$, all independently of $v$. The data for this obstruction are the stationary means $\mathcal D(v)=(\avg{O_\ell\rho_{v,c_\ell,V_\ell}})_\ell$ at those fixed finite-amplitude controls. For each control, the stationary density converges as $v\to+\infty$ or $-\infty$ to
\begin{equation}\label{eq:fastlimit}
\rho_{\ell,\infty}(x,y)=
\frac{e^{\overline{\log c_\ell+V_\ell}(x)}/c_\ell(x,y)}
{\avg{e^{\overline{\log c_\ell+V_\ell}(x)}/c_\ell(x,y)}} ,
\end{equation}
where the bar is the normalized $y$ average. Appendix~\ref{app:fast} proves convergence in $L^1$ by a Fisher-information bound and compactness. Thus the finite data vectors at $v$ and $2v$ approach one another while their baseline dissipations differ by $3v^2$. Uniformly stable dissipation recovery over this unbounded-force class is impossible for such a fixed protocol.

This statement does not address all ideal response functionals, adaptive controls, or a bounded force class. The uniqueness proof fixes a model before increasing spatial frequency; the obstruction fixes a finite protocol before increasing the drive. These quantifiers are different. The argument does not differentiate the large-drive limit; it therefore does not by itself cover an arbitrary finite list of response derivatives.

\section{Checks of the response identities}\label{sec:numerics}
\begin{figure*}[t]
\centering\includegraphics[width=0.94\textwidth]{figures/saved_interface_errors.pdf}
\caption{Checks of the two extraction operations. Left: fixed interface frequency $K=9$ with increasing carrier frequency $N$, testing recovery of an interior tensor Fourier coefficient. Middle: saved current and response trace errors along $N=512K$. Right: omitting the Hessian corrections leaves a nonzero error, approaching the separately predicted value $2|j|$. All values come from the retained scalar Fourier oracle. Lines connect samples; none is a fitted rate, a noise bound, or a general justification of the diagonal schedule.}\label{fig:interface-errors}
\end{figure*}
\subsection{Scalar extraction and forward validation}
The supplied computations test distinct parts of the inference chain. Table~\ref{tab:interface} reports a noiseless boundary extraction at $F=(0.4,0.7)$ using a Fourier oracle that supplies scalar $H,T$ values. The complex control mode $h=e^{i(2x+y)}$ represents two real quadratures. The extraction routine recovers the tested boundary Fourier coefficients of $j$ and $v_h-hj$; it is not given their forward fields.

\begin{table}[tb]
\centering\small
\begin{tabular}{rrrr}
\toprule
$K$ & Current error & Response error & Uncorrected\\
\midrule
17  & $4.4690\,10^{-4}$ & $3.03364\,10^{-2}$ & 1.70580\\
33  & $1.1923\,10^{-4}$ & $7.92658\,10^{-3}$ & 1.63680\\
65  & $3.1321\,10^{-5}$ & $2.03429\,10^{-3}$ & 1.61870\\
129 & $8.5502\,10^{-6}$ & $5.15549\,10^{-4}$ & 1.61403\\
\bottomrule
\end{tabular}
\caption{Saved scalar extraction of boundary Fourier coefficients. $K$ is the interface Fourier frequency; the carrier frequency is $N=512K$. Errors are complex Euclidean vector errors for the tested coefficients. The response column targets $v_h-hj$. Omitting the two Hessian terms in \eqref{eq:variationsymbol} leaves an error tending to $2|j|\simeq1.61245$. The uncorrected column omits the Hessian terms in the extraction formula; it does not test insufficiency of complete $T$. This schedule has no proved joint-limit or resolution rate.}\label{tab:interface}
\end{table}

A separate piecewise Chebyshev/Fourier solver uses the exact binary source and the manufactured fields
\begin{equation}\label{eq:manufactured}
\begin{aligned}
\rho={}&1+0.015\cos(x+y)+0.0075\sin(2x-y),\\
j={}&\bigl(0.4+0.01\cos(x+2y),\\
&\hspace{3em}0.7-0.005\cos(x+2y)\bigr),\\
F={}&(j+\nabla\rho)/\rho .
\end{aligned}
\end{equation}
At the finer grid, the sampled values of $\kappa$ lie between $-0.118752$ and $-0.0218831$. The current and response jump errors, measured by maximum absolute component error, are $5.90\times10^{-11}$ and $1.15\times10^{-10}$, respectively. Omitting the $hj$ correction gives an error of about $0.2085$. This test uses forward-computed fields and does not certify the continuum margin.

All 28 retained panel linear solves passed their recorded residual checks, with maximum relative residual $4.93\times10^{-11}$. Independent real-control panel responses agree with the Fourier oracle to $7.03\times10^{-14}$ for $H$ and $1.77\times10^{-13}$ for $T$. Earlier computations check the tangential subleading coefficient and the third-response identity in three dimensions; their original programs and outputs are retained in the supporting package.

The displayed results are retained computations. During review, the scalar extraction and independent panel/Fourier and finite-control checks were rerun, with agreement at numerical precision; those reruns are recorded separately in the companion. These checks distinguish the correct formulas from specific omission controls. They do not establish uniqueness against all competitors, reconstruct a general unknown force from finite scalar data, or quantify noise sensitivity.

\subsection{Finite formal verification}\label{sec:verification}
The accepted Lean~4 companion, using mathlib~\cite{lean4,mathlib2020}, verifies the finite decoder $\Ddec_n(\Eenc_n(z))=z$, its injectivity, and the corrected reconstruction of $(j,v_h)$ from tensors already satisfying $M=\Eenc_n(j)$ and $M_h=\Eenc_n(v_h-hj)$. It also proves, for a known unit normal,
\begin{equation}\label{eq:conditioning}
2\norm{\Eenc_n(z)}_{\mathrm F}^2=|z|^2+(z\cdot n)^2,
\end{equation}
and the sharp squared inverse bound
\[
|z-w|^2\le2\norm{\Eenc_n(z)-\Eenc_n(w)}_{\mathrm F}^2.
\]
Equality holds exactly when $(z-w)\cdot n=0$. These statements include zero and purely tangential currents. Appendix~\ref{app:finite} gives the elementary proofs and names the accepted source files.

The formal inputs are valid encoder images with the same supplied normal. The bound does not control acquisition of those images from noisy $H,T$. Response extraction, PDE transmission, factor continuation, and force uniqueness are proved analytically in this article and are outside the accepted Lean scope. The accompanying verification note preserves the original acceptance records and identifies the missing dependency configuration needed for a clean standalone rebuild. No new Lean compilation was performed during this revision.

\section{Discussion}\label{sec:discussion}
The binary observation has two roles. Its values make the equilibrium-detection argument complete, and its known interface jump calibrates tensors extracted from the nonlinear response. The planar compatibility criterion then turns this local calibration into global force identification. The explicit oblique reference supplies a robust nonempty class, while the tangential theorem shows that complete first-order blindness can coexist with higher-order identifiability.

The most direct remaining problem is quantitative acquisition. Tensor localization, interface differentiation, factor continuation, and the transverse coefficient each require estimates in an appropriate data norm before a finite-resolution inverse can be claimed. The finite encoder bound in \eqref{eq:conditioning} addresses only the algebraic interface-decoding step after the tensor is known. The other stages may amplify error severely.

General reference forces, current zeros, an unknown diffusion tensor, and a smooth replacement of the binary reporter remain outside the main theorem. It is also unresolved whether $H$ alone suffices on the planar open class. The leading-symbol counterexample does not answer that question. The present contribution is a sufficiency statement for the specified complete data, together with explicit reasons why several weaker observations are inadequate.

\newpage % Keep the closing statements together in the second column.
\section*{Author contributions and AI assistance}\label{sec:contributions}
Mark Gladden directed the AbPh research program at EQP AI, designed and operated its prototype research workflow, and supervised the research and manuscript preparation. OpenAI models contributed to hypotheses, derivations, numerical programs, literature comparison, criticism, scoped Lean formalization, and writing. The accompanying records contain repeated internal AI review, including an earlier blind assessment of Original+DRE1. The present revision includes an additional AI scientific review of the manuscript. These are not external human peer review. The manuscript retains the scientific claims through DRE3 and the accepted finite formal companion; any newly proposed strengthening is recorded separately from those claims.

\section*{Acknowledgments and availability}
The author acknowledges the prior work cited at the points where its control models, inverse-problem methods, and compatibility arguments enter, and the contributors to Lean and mathlib. Citation implies neither participation nor endorsement.

The accompanying editable package contains the manuscript, supporting proof notes, numerical source, saved values and scoped rerun results, the accepted finite Lean sources and build records, a claim-to-source map, and a comparison-paper source/version index. The source/version index identifies the reused comparison full texts in the supplied review input and gives original URLs for additional papers; seventeen comparison full texts are preserved privately with their original URLs and versions. A public archive reference has not yet been assigned.

\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{Oscillatory expansions and ordered extraction}\label{app:oscillatory}
This appendix records the estimates underlying Lemma~\ref{lem:symbols} and \eqref{eq:forcecoefficient}. Throughout, the subscript $0$ on a Sobolev space means zero spatial mean; for distributions it means annihilating constants. It does not denote a boundary-trace condition. All constants may depend on the fixed force, control directions, and envelopes. None is asserted to be uniform on an unbounded force class or as localization approaches the reporter interface.

\subsection{The leading Hessian tensor}
Write $Q=|\xi|^2$ and $p=\psi(j\cdot\xi)$. For $h_N=\psi\cos(N\xi\cdot x)$ the leading ansatz is
\begin{equation}\label{eq:ansatzreal}
\eta_N^{(0)}=\frac{p}{NQ}\sin(N\xi\cdot x).
\end{equation}
The order-$N$ terms in $L\eta_N^{(0)}$ and $j\cdot\nabla h_N$ agree. Their difference has bounded smooth oscillatory amplitudes, together with $O(N^{-1})$ terms. Integration by parts in the direction $\xi$ gives an $H^{-1}$ residual of order $N^{-1}$. The mass of the smooth localized ansatz decays faster than any power of $N$; subtracting its mass times $\rho$ imposes zero mean without changing its image under $L$.

On zero-mean functions the fixed elliptic operator has a bounded inverse
$L^{-1}:H^{-1}_0\to H^1_0$. Fredholm solvability uses the constant adjoint nullspace, while the stationary nullvector $\rho$ is removed by the mean constraint. Hence
\[
\eta_{h_N}=\eta_N^{(0)}+O_{H^1}(N^{-1}),\qquad
\norm{\eta_{h_N}}_{L^2}=O(N^{-1}).
\]
In \eqref{eq:firstsecond} the drift term tends to zero. The gradient term is
\[
2\avg{\psi^2\frac{(j\cdot\xi)(b\cdot\xi)}{Q}
\cos^2(N\xi\cdot x)}+O(N^{-1}).
\]
Averaging the cosine square gives \eqref{eq:symbol}. Polarization and localized squares determine its continuous quadratic-form density in each sector; the directions $e_i,e_i+e_j$ then determine $S$.

\subsection{Differentiating at a positive background}
Fix $h,\psi,\xi$ and a compact interval $I$ containing zero on which $c_e=1+eh\ge c_*>0$. Write $L_e=L_{F,c_e}$, $j_e=c_e(F\rho_e-\nabla\rho_e)$, and fix $\avg{u_e}=0$, where
\[
\diver(c_e\nabla u_e)+c_eF\cdot\nabla u_e=O-q_e.
\]
Let $\zeta_{e,N}$ be the zero-mean response to the additive direction $c_e\psi_N$. Then
\[
L_e\zeta_{e,N}=\diver(\psi_Nj_e),\qquad
\zeta^{(0)}_{e,N}=\frac{\psi(j_e\cdot\xi)}{c_eN|\xi|^2}\sin(N\xi\cdot x).
\]
Subtract $\avg{\zeta^{(0)}_{e,N}}\rho_e$ from the ansatz to impose zero mean. Its mass and its $e$ derivative decay faster than every power of $N$. The residual and its $e$ derivative have $H^{-1}$ norm $O(N^{-1})$, uniformly for $e\in I$: their smooth oscillatory amplitudes are uniformly bounded, and integration by parts in the fixed carrier direction gains one power of $N$.

On the fixed zero-mean spaces, $L_e^{-1}:H^{-1}_0\to H^1_0$ is uniformly bounded, as is
\[
\partial_eL_e^{-1}=-L_e^{-1}(\partial_eL_e)L_e^{-1}.
\]
Consequently the error between the exact response and the normalized ansatz, and its $e$ derivative, are $O(N^{-1})$ in $H^1$. The exact Hessian formula is
\[
D^2\Q(c_e)[c_e\psi_N,c_e\psi_N]
=-2\avg{c_e\psi_N\nabla u_e\cdot(F\zeta_{e,N}-\nabla\zeta_{e,N})}.
\]
The factor $c_e$ in this pairing cancels the factor $c_e^{-1}$ in the leading density response. Substitution and averaging the squared carrier give
\[
D^2\Q(c_e)[c_e\psi_N,c_e\psi_N]
=\avg{\psi^2\frac{(j_e\cdot\xi)(\nabla u_e\cdot\xi)}{|\xi|^2}}+r_N(e),
\qquad
\sup_{e\in I}\bigl(|r_N(e)|+|r_N'(e)|\bigr)\le C/N.
\]
Here $C$ may depend on the fixed force, $h,\psi,\xi$, and $I$. The support of $\psi$ stays inside one sector, so the adjoint amplitudes and their parameter derivatives are smooth there. Differentiation of the limit at $e=0$ is therefore justified. The chain rule gives
$T[h,\psi_N,\psi_N]+2H[h\psi_N,\psi_N]$ and the tensor $S_h$ in \eqref{eq:variationsymbol}. For distinct probes the correction is
$H[h\psi_N,\chi_N]+H[\psi_N,h\chi_N]$.

\subsection{The transverse force coefficient}
For a smooth real amplitude $\chi$ and $h_N=\chi e^{iN\xi\cdot x}$, put $p=\chi(j\cdot\xi)$ and
$\partial_\xi=\xi\cdot\nabla$. Conjugating $L=\Delta-F\cdot\nabla-\diver F$ gives
\[
e^{-iN\xi\cdot x}Le^{iN\xi\cdot x}
=-N^2Q+iN(2\partial_\xi-F\cdot\xi)+L.
\]
An expansion $\eta_N=e^{iN\xi\cdot x}\sum_{r=1}^4 a_rN^{-r}$ begins with
\begin{equation}\label{eq:complexcoefficients}
a_1=-\frac{ip}{Q},\qquad
a_2=\frac{2\partial_\xi p-(F\cdot\xi)p}{Q^2}
-\frac{j\cdot\nabla\chi}{Q}.
\end{equation}
Choose $a_3,a_4$ recursively to cancel the next two orders. The remaining residual is $O(N^{-3})$ in $L^2$. After subtracting the superalgebraically small mass, the fixed-model inverse $L^{-1}:L^2_0\to H^2_0$ makes the correction $O(N^{-3})$ in $H^2$. The terms involving $a_3,a_4$ contribute $O(N^{-2})$ after one derivative.

Since $v_{h_N}-h_Nj=F\eta_N-\nabla\eta_N$, projection by $P_\xi$ removes every leading derivative of the carrier, including the longitudinal $a_2$ term. The remaining leading expression is
\[
-\frac{i}{NQ}e^{iN\xi\cdot x}P_\xi(pF-\nabla p),
\]
which proves \eqref{eq:forcecoefficient}. The same finite expansion can be differentiated along a fixed smooth force curve; this does not imply a norm estimate uniform over arbitrary perturbations.

There are separate exact-data operations here: recovery of $S$ and each $S_h$ at fixed envelopes, determination of their one-sided interface jets, and subsequently the limit in the frequency of $h_N$. Each operation acts on fields already determined by the preceding one. A diagonal schedule such as the numerical choice $N=512K$ is not supplied with a general error theorem.

\section{Regularity and persistence of the planar criterion}\label{app:regularity}
The openness assertion needs one-sided derivatives through third order, because $\kappa$ contains first derivatives of $W$ and $W$ contains second derivatives of $u$. For the fixed stripe these derivatives can be controlled directly.

Fix the adjoint by $\avg u=0$. For $F$ close to $F_0$ in $C^{3,\alpha}$, the normalized stationary density depends continuously on $F$ in $C^{3,\alpha}$ and the current in $C^{2,\alpha}$. Global elliptic estimates give continuous dependence of $u$ in $W^{2,p}$ for every fixed finite $p$. Choose $p$ so that $\nabla u$ is controlled in $C^{0,\alpha}$.

Because the reporter is independent of $y$, its distributional $y$ derivative is zero. Differentiating the adjoint equation tangentially gives
\begin{equation}\label{eq:tangentialregularity}
(\Delta+F\cdot\nabla)u_y=-(\partial_yF)\cdot\nabla u.
\end{equation}
The right side is globally $C^{0,\alpha}$, and the periodic mean of $u_y$ is zero. Global Schauder estimates control $u_y$ in $C^{2,\alpha}$, including continuous dependence on $F$. This supplies all third derivatives of $u$ containing a $y$ derivative.

In each closed reporter sector,
\begin{equation}\label{eq:normalregularity}
\begin{aligned}
u_{xx}&=O-q-u_{yy}-F\cdot\nabla u,\\
u_{xxx}&=-u_{xyy}-(\partial_xF)\cdot\nabla u
-F\cdot\nabla u_x .
\end{aligned}
\end{equation}
These equations provide the remaining one-sided derivatives. Applying the same equations to differences supplies their continuity. The relevant nullspaces are fixed by normalization; compatibility of the adjoint source uses the corresponding $q$. Estimates can be made uniform on a sufficiently small coefficient neighborhood.

It follows that $\kappa$ varies continuously in the supremum norm on both closed sectors. The strict lower bound \eqref{eq:obliquemargin} and the positive constant $|j_0|$ therefore persist for all sufficiently small smooth perturbations. This proves existence of the radius in Theorem~\ref{thm:open}. It gives neither a computable radius nor a bounded inverse for the response map.

\section{A complementary Hessian theorem for tangential currents}\label{app:tangential}
The following result retains a class excluded by the dense-visibility hypothesis in the planar proof. A translation of the $x$ coordinate changes the stripe $\{\cos x>0\}$ used in its original derivation to $\{0<x<\pi\}$; the same translation applies to the force, density, and labeled controls.

\begin{theorem}[Linearly invisible tangential references]\label{thm:tangential}
Let $m\ge1$, $D=I$ on $\Torus_x\times\Torus_y^m$, and let $O$ be a fixed half-circle stripe in $x$. Suppose $p_*(x),s_*(y)>0$ are smooth periodic densities of mean one and $J_*(x,y)\in\R^m$ is smooth, nowhere zero, and satisfies $\diver_yJ_*=0$. Define
\[
F_*=\left(\frac{p_*'}{p_*},
\frac{J_*+\nabla_ys_*}{s_*}\right).
\]
For every smooth periodic competitor $F$,
\[
q_F=q_{F_*},\qquad H_F=H_{F_*}\quad\Longrightarrow\quad F=F_*.
\]
The reference has $\rho_*=p_*s_*$, $j_*=(0,p_*J_*)$, $G_*\equiv0$, and
$\sigma_*=\avg{p_*|J_*|^2/s_*}$.
\end{theorem}

The restriction applies to the reference only. For $m=1$, solenoidality makes $J_*$ independent of $y$. For $m\ge2$, its direction and magnitude may vary in every coordinate. Individual current components may vanish.

The proof first recovers $\mathcal W$ and its two zero sections from the leading Hessian tensor. A subleading coefficient of the same Hessian then determines the hidden drift and density on one section. Finally, smoothness at both zero sections fixes the remaining $x$-dependent scale. The measured baseline mean enters through $f=O-q_*$.

\subsection{Equal leading data force the competitor's structure}
For the reference, $u_*=u_*(x)$. Let
\[
f=O-q_*,\quad w_*=u_*',\quad
\mu_*=p_*w_*,\quad k_*=p_*J_*,\quad
\mathcal W=w_*k_*=\mu_*J_*.
\]
The adjoint equation gives $\mu_*'=p_*f$, and $\avg{w_*}_x=0$. The function $\mu_*$ is strictly increasing in one reporter sector and strictly decreasing in the other. Its weighted zero integral forces both signs, so it has exactly two simple zeros, strictly inside the sectors. Since $J_*$ never vanishes, $\mathcal W$ vanishes exactly on these two sections.

Equal Hessians give
\begin{equation}\label{eq:tangenttensor}
\sym(j\otimes\nabla u)=\sym(e_x\otimes\mathcal W).
\end{equation}
Away from the two sections, the two factor lines are distinct and their assignment is constant on each connected slab. A swapped assignment would imply $u_x=0$ and a nonvanishing $\nabla_yu$ on every compact hidden torus in that slab. The maximum of a real periodic function contradicts this. Hence
\[
\nabla u=w(x)e_x,\qquad j=(0,k(x,y)),\qquad wk=\mathcal W.
\]
The adjoint equation $w'+F_xw=f$ shows that $F_x$ depends only on $x$ off the sections and then everywhere by smoothness. Since $j_x=0$, $\rho_x=F_x\rho$, so
\begin{equation}\label{eq:tangentstructure}
\rho=p(x)s(y),\quad F_x=p'/p,\quad
F_y=(J+\nabla_ys)/s,\quad k=pJ,\quad \diver_yJ=0.
\end{equation}
Normalize both factors to mean one. These properties have been deduced for the unrestricted competitor.

The periodic derivative $w$ has zero mean and is nonzero away from the two zero sections of $\mathcal W$, so it takes both signs. A continuous periodic function taking both signs has at least two distinct zeros on the circle; here those zeros can occur only at the two known sections. At either zero the adjoint equation gives $w'=f\ne0$, so both zeros are simple. Differentiating $wk=\mathcal W$ at either section $x=x_0$ gives
\begin{equation}\label{eq:slicecurrent}
k_0(y)=k(x_0,y)=\frac{\partial_x\mathcal W(x_0,y)}{f(x_0)}
=k_*(x_0,y)\ne0 .
\end{equation}
Consequently the competitor current is also nowhere zero.

\subsection{The subleading Hessian field}
Fix $\xi\in\Z^m\setminus\{0\}$, put $Q=|\xi|^2$,
$k_\xi=k\cdot\xi$, $F_\xi=F_y\cdot\xi$, and
$\partial_\xi=\xi\cdot\nabla_y$. For $h_N=a(x)\beta(y)\cos(N\xi\cdot y)$, with $a$ supported inside a sector,
\begin{equation}\label{eq:tangentialsubleading}
\begin{aligned}
\lim_{N\to\infty}2Q^2N^2H[h_N,h_N]
&=\avg{a^2\beta^2K_\xi},\\
K_\xi&=2fR_\xi-\partial_x(wR_\xi),\\
R_\xi&=k_\xi F_\xi-\partial_\xi k_\xi.
\end{aligned}
\end{equation}
In particular, the derivative of the variable current must be retained.

Here is the coefficient calculation. Set $\chi=a\beta$. The complex density response starts as
\[
e^{-iN\xi\cdot y}\eta
=-\frac{ik_\xi\chi}{NQ}
+\frac1{N^2}\left\{
\frac{2\partial_\xi(k_\xi\chi)-F_\xi k_\xi\chi}{Q^2}
-\frac{k\cdot\nabla_y\chi}{Q}\right\}+O_{L^2}(N^{-3}).
\]
Continue the expansion through $N^{-4}$ before applying the fixed elliptic inverse as in Appendix~\ref{app:oscillatory}. The exact Hessian identity, integrated only in $x$, is
\[
H[h,h]=-2\avg{(fh+w\partial_xh)\eta_h}.
\]
It avoids differentiating the displayed remainder. The leading sine--cosine product has superalgebraically small integral in the hidden variable. The next coefficient yields
\[
Q^2N^2H\longrightarrow
\avg{(fa+wa')a\{
\beta^2(k_\xi F_\xi-2\partial_\xi k_\xi)
-2k_\xi\beta\partial_\xi\beta
+Q\beta\,k\cdot\nabla_y\beta\}}.
\]
Integration in $y$ converts the middle derivative term into
$+\beta^2\partial_\xi k_\xi$ and eliminates the last term by $\diver_yk=0$. Integration in $x$ gives \eqref{eq:tangentialsubleading}. Localized separable squares recover $K_\xi$, and finitely many directions determine its quadratic tensor.

\subsection{A critical section fixes the hidden density}
At $x_0$, $w=0$ and $w'=f$, so the known fields satisfy
\begin{equation}\label{eq:slicedrift}
\frac{K_\xi(x_0,y)}{f(x_0)}
+\partial_\xi(k_0\cdot\xi)
=(k_0\cdot\xi)(F_y(x_0,y)\cdot\xi).
\end{equation}
Let $M(y)$ be the symmetric matrix defined by the left quadratic form. With $b_0(y)=F_y(x_0,y)$,
\[
M=\sym(k_0\otimes b_0),\qquad
b_0=\frac{2Mk_0}{|k_0|^2}
-\frac{k_0^{\mathsf T}Mk_0}{|k_0|^4}k_0 .
\]
The known nonzero $k_0$ therefore determines the whole slice drift. Equation \eqref{eq:tangentstructure} implies
$\Delta_ys-\diver_y(b_0s)=0$. Its positive normalized stationary solution on the connected hidden torus is unique, giving $s=s_*$. No potential response or density observation has been added.

\subsection{A weighted trace fixes the remaining functional scale}
Set $\mu=pw$ and
\[
C(x)=\avg{s\sum_{i=1}^mK_{e_i}}_y,\qquad
E(x)=\avg{|J|^2}_y>0 .
\]
Indeed,
\[
s\sum_iR_{e_i}=p|J|^2+pJ\cdot\nabla_y s-ps\,\diver_yJ.
\]
The last term vanishes pointwise, and periodicity with $\diver_yJ=0$ makes the mean of $J\cdot\nabla_y s$ vanish. Thus $\avg{s\sum_iR_{e_i}}_y=pE$, whence
\begin{equation}\label{eq:weightedtrace}
C=2fpE-(\mu E)'=\mu'E-\mu E'.
\end{equation}
This cancellation uses the \emph{trace}; it need not hold for individual weighted directional components.

Equal $\mathcal W$ gives $J=t(x)J_*$ and $\mu=\mu_*/t$. The factor $t$ extends smoothly and nonvanishingly across the simple zeros of both $\mu$'s. Away from those zeros, its smoothness also follows from
$t=\avg{J\cdot J_*}_y/E_*$, including across the reporter boundaries. Put $d_0=t-1$. Substituting $E=t^2E_*$ in the common \eqref{eq:weightedtrace} gives
\begin{equation}\label{eq:cuberoot}
3\mu_*E_*d_0'=(\mu_*'E_*-\mu_*E_*')d_0,\qquad
d_0=C_0|\mu_*|^{1/3}E_*^{-1/3}
\end{equation}
on each interval between zeros. Continuity transports the interval constant across a reporter boundary. A nonzero solution is not $C^1$ at a simple zero of $\mu_*$, whereas $t$ is smooth. Both constants vanish. Thus $J=J_*$, $\mu=\mu_*$, and $\mu'=pf$ gives $p=p_*$. Equation \eqref{eq:tangentstructure} proves the theorem.

This is an exact-data uniqueness argument. The signal is of order $N^{-2}$, recovered fields are differentiated, and smooth continuation is imposed at singular endpoints. No bounded inverse or open neighborhood of unrestricted reference forces follows from this theorem.

\section{A nonempty higher-dimensional family}\label{app:higher}
For $d=3$, choose the indicator of a periodic Euclidean ball of radius $0<R_0<\pi$ centered at zero and let
\[
\rho=1,\qquad j_\epsilon=F_\epsilon
=\epsilon(\sin z,\cos z,1),\qquad \epsilon\ne0.
\]
The field is divergence free, has length $\sqrt2|\epsilon|$, and satisfies
$j_\epsilon\cdot\curl j_\epsilon=\epsilon^2$. At $\epsilon=0$, cubic symmetries give critical points of the Poisson solution at zero and at $(\pi,\pi,\pi)$, with Hessians
\[
\nabla^2u_0(0)=\frac{1-q_0}{3}I,\qquad
\nabla^2u_0(\pi,\pi,\pi)=-\frac{q_0}{3}I,\qquad
q_0=\frac{R_0^3}{6\pi^2}.
\]
Both points lie strictly inside their respective reporter sectors. Elliptic dependence and the finite-dimensional implicit function theorem preserve the two nondegenerate critical points for sufficiently small nonzero $\epsilon$. At either perturbed point,
$\nabla(j_\epsilon\cdot\nabla u_\epsilon)
=\nabla^2u_\epsilon\,j_\epsilon\ne0$.
Analyticity inside each of the two connected sectors then makes $j_\epsilon\cdot\nabla u_\epsilon\ne0$ dense there.

This verifies the hypotheses of Corollary~\ref{cor:higher}. Small positive normalized analytic density perturbations and small divergence-free analytic current perturbations give an infinite-dimensional family by setting $F=(j+\nabla\rho)/\rho$. The positivity, helicity, and critical-point conditions persist; analyticity supplies the dense visibility. This construction is not a genericity assertion for all smooth forces. No certified numerical upper bound on the drive or perturbation size is supplied.

For $d>3$, append zero current components and use a $d$-dimensional ball. The three-form $\alpha\wedge d\alpha$ stays nonzero, and the two Hessians are $(1-q_0)I/d$ and $-q_0I/d$. The same argument applies. The critical points establish nonemptiness of this example family; the interface-based uniqueness corollary does not assume them.

\section{Equilibrium detection with calibrated anisotropic diffusion}\label{app:anisotropic}
The equilibrium-detection proposition has a broader inherited form than the force-uniqueness theorem. Let $D(x)$ be a known smooth symmetric positive-definite tensor, let
$J[z]=D(Fz-\nabla z)$, and let the kinetic intervention be $L_cz=-\diver(cJ[z])$. Set $j=J[\rho]$ and solve
$DF\cdot\nabla u+\diver(D\nabla u)=O-q$. For localized oscillations,
\[
\lim_{N\to\infty}H[\psi\cos(N\xi\cdot x),\psi\cos(N\xi\cdot x)]
=\avg{\psi^2\frac{(j\cdot\xi)(D\nabla u\cdot\xi)}{\xi^{\mathsf T}D\xi}}.
\]
The same fixed elliptic inverse estimate proves this formula. Known $D$ removes the denominator and determines $\sym(j\otimes D\nabla u)$. If $H=0$, contraction with $D\nabla u$, density of $\nabla u\ne0$, and continuity give $j=0$. The converse again holds because the equilibrium density is unchanged by every scalar kinetic control.

This does not extend Theorem~\ref{thm:open} to variable or anisotropic diffusion. The force theorem uses calibrated $D=I$, and its interface and planar calculations have been stated for that model only.

\section{Fast-advection obstruction for a fixed finite protocol}\label{app:fast}
Consider $F_v=ve_y$ with a fixed smooth positive $c$ and smooth conservative control $V$. The controlled current is
$c[(ve_y+\nabla V)\rho-\nabla\rho]$. Put $\phi=c\rho$ and $U=\log c+V$. Up to normalization, stationarity becomes
\[
\Delta\phi-\diver(\phi\nabla U)-v\partial_y\phi=0.
\]
Normalize $\avg\phi=1$ for the argument, then recover $\rho$ by dividing by $c$ and renormalizing. Multiplication by $\log\phi$ and integration show
\[
I(\phi):=\avg{\frac{|\nabla\phi|^2}{\phi}}
=\avg{\nabla U\cdot\nabla\phi}
\le\norm{\nabla U}_\infty\sqrt{I(\phi)}.
\]
The constant advection term integrates to zero. Hence $\sqrt\phi$ is uniformly bounded in $H^1$. Rellich compactness yields a subsequence converging strongly in $L^2$ for $\sqrt\phi$, and thus in $L^1$ for $\phi$.

Divide the weak stationary equation by $v$ to obtain $\partial_y\phi_\infty=0$. Write $\phi_\infty=f(x)$. Testing the original equation against functions of $x$ removes the advection before taking the limit and gives
$f''-(f\overline U')'=0$.
Its unique positive normalized periodic solution is proportional to $e^{\overline U}$: integrating the first-order flux equation over a period after multiplication by $e^{-\overline U}$ forces the flux to vanish. Every convergent subsequence has that same limit, so the full family converges. Since $c$ is bounded above and below, renormalization gives \eqref{eq:fastlimit} in $L^1$, for either sign of unbounded $v$.

Bounded reporters, including a binary reporter, therefore have convergent expectations. For any fixed finite list of controls and reporters, the data at $v$ and $2v$ become arbitrarily close while the baseline entropy-production gap is $3v^2$. This rules out a uniform modulus of continuity for dissipation recovery on the unbounded-force class. It gives no convergence rate and no obstruction to exact full-functional uniqueness or to adaptive increasing-resolution experiments.

\section{Derivative injectivity is a separate statement}\label{app:derivative}
The analytic arguments also establish zero derivative kernel at the admissible references. Here zero derivative means that every fixed-control evaluation has zero first variation along a fixed smooth force curve. This is useful as a consistency statement, but it is not a substitute for the nonlinear uniqueness proofs.

At a reference of Theorem~\ref{thm:criterion}, take a fixed smooth force curve with $\dot H=\dot T=0$. The differentiated extraction formulas give $\dot S=\dot S_h=0$. On the independent-factor set,
$\dot j=tj$ and $\dot b=-tb$. Divergence and gradient compatibility make $t$ constant; variation of the first interface identity gives $\dot j|_\Gamma=0$, hence $t=0$. Similarly
$\dot v_h=t_hj$ and $\nabla\dot u_h=-t_hb$; the second interface identity forces $t_h=0$. Differentiating the transverse coefficient then yields
$(j\cdot\xi)P_\xi\dot F=0$, so $\dot F=0$.

For Theorem~\ref{thm:tangential}, assume $\dot q=\dot H=0$. The blocks of the differentiated tensor force $\dot j_x=0$, $\dot u=U(x)$, and
$w\dot k+\dot w k=0$. The linearized adjoint and current equations show
$\dot\rho/\rho=r(x)+t(y)$ and identify the perturbation with a tangent to the structured family \eqref{eq:tangentialfamily}. At a critical section, $\dot w=\dot w'=0$. Taking the $x$ derivative of $w\dot k+\dot w k=0$ there, and using $w=0$ and $w'=f\ne0$, gives $f\dot k_0=0$. Thus $\dot k_0=0$. Differentiating \eqref{eq:slicedrift} gives $\dot b_0=0$, so uniqueness of the normalized slice stationary equation gives $\dot s=0$. The linearized weighted-trace identity is the homogeneous equation in \eqref{eq:cuberoot}; smoothness again forces its solution to vanish. Thus $\dot p=\dot J=0$ and $\dot F=0$.

The fixed-family elliptic expansions justify these differentiations. Neither conclusion supplies a lower bound for the derivative in matched function-space norms or a noise estimate. In particular, nonlinear neighborhood uniqueness was proved from the strict $\kappa$ margin, not inferred from derivative injectivity.

\section{The finite tensor calculation checked in Lean}\label{app:finite}
For a known unit vector $n$, direct contraction of $\Eenc_n(z)=(zn^{\mathsf T}+nz^{\mathsf T})/2$ gives
\[
\Eenc_n(z)n=\frac{z+(z\cdot n)n}{2},\qquad
n^{\mathsf T}\Eenc_n(z)n=z\cdot n.
\]
These two identities prove $\Ddec_n(\Eenc_n(z))=z$ without assuming that $z$ or its normal component is nonzero. Applying the decoder to $M=\Eenc_n(j)$ and $M_h=\Eenc_n(v_h-hj)$ proves \eqref{eq:traceinverse} once those tensor equalities are available.

Entrywise expansion, with explicit Euclidean and Frobenius sums, gives the more general identity
\[
2\norm{\Eenc_n(z)}_{\mathrm F}^2=|z|^2|n|^2+(z\cdot n)^2.
\]
For unit $n$, apply it to $z-w$ and use linearity to obtain \eqref{eq:conditioning} and its squared inverse bound. Equality holds if and only if $(z-w)\cdot n=0$. With $n=(1,0)$ and $z=(0,1)$,
$|z|^2=1$ and $\norm{\Eenc_n(z)}_{\mathrm F}^2=1/2$, proving sharpness of the universal squared constant.

The accepted files are \texttt{C134TensorCalibration.lean} and
\texttt{C134TensorConditioning.lean}. Their declarations include
\texttt{C134.decode\_encode},
\texttt{C134.recover\_response\_from\_tensors},
\texttt{C134.calibrated\_pair\_injective},
\texttt{C134.encode\_hsSq},
\texttt{C134.inverse\_squared\_bound}, and
\texttt{C134.squared\_factor\_two\_is\_sharp}.
The supporting verification note maps all audited declarations and states the build-context limitations. The PDE production of $M,M_h$ is not among these declarations.

\clearpage
\begingroup\small
\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{19}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Gao et~al.(2024)Gao, Chun, and Horowitz]{gao2024}
Qi~Gao, Hyun-Myung Chun, and Jordan~M. Horowitz.
\newblock Thermodynamic constraints on kinetic perturbations of homogeneous
  driven diffusions.
\newblock \emph{EPL}, 146:\penalty0 31001, 2024.
\newblock \doi{10.1209/0295-5075/ad40cd}.
\newblock URL \url{https://arxiv.org/abs/2404.09860}.

\bibitem[Gao et~al.(2022)Gao, Chun, and Horowitz]{gao2022}
Qi~Gao, Hyun-Myung Chun, and Jordan~M. Horowitz.
\newblock Thermodynamic constraints on the nonequilibrium response of
  one-dimensional diffusions.
\newblock \emph{Physical Review E}, 105\penalty0 (1):\penalty0 L012102, 2022.
\newblock \doi{10.1103/PhysRevE.105.L012102}.
\newblock URL \url{https://arxiv.org/abs/2112.05796v2}.

\bibitem[Owen et~al.(2020)Owen, Gingrich, and Horowitz]{owen2020}
Jeremy~A. Owen, Todd~R. Gingrich, and Jordan~M. Horowitz.
\newblock Universal thermodynamic bounds on nonequilibrium response with
  biochemical applications.
\newblock \emph{Physical Review X}, 10\penalty0 (1):\penalty0 011066, 2020.
\newblock \doi{10.1103/PhysRevX.10.011066}.
\newblock URL \url{https://arxiv.org/abs/1905.07449v2}.

\bibitem[Basu et~al.(2015)Basu, Kr{\"u}ger, Lazarescu, and Maes]{basu2015}
Urna Basu, Matthias Kr{\"u}ger, Alexandre Lazarescu, and Christian Maes.
\newblock Frenetic aspects of second order response.
\newblock \emph{Physical Chemistry Chemical Physics}, 17:\penalty0 6653--6666,
  2015.
\newblock \doi{10.1039/C4CP04977B}.
\newblock URL \url{https://arxiv.org/abs/1410.7450v2}.

\bibitem[Bao and Liang(2026)]{bao2026}
Ruicheng Bao and Shiling Liang.
\newblock Nonlinear response identities and bounds for nonequilibrium steady
  states, 2026.
\newblock URL \url{https://arxiv.org/abs/2412.19602v6}.
\newblock Version 6, 2 March 2026.

\bibitem[Chun et~al.(2026)Chun, Kwon, Park, and Lee]{chun2026}
Hyun-Myung Chun, Euijoon Kwon, Hyunggyu Park, and Jae~Sung Lee.
\newblock Fluctuation-response theory for nonequilibrium {Langevin} dynamics,
  2026.
\newblock URL \url{https://arxiv.org/abs/2601.16387v1}.
\newblock Version 1, 23 January 2026.

\bibitem[Kwon et~al.(2026)Kwon, Chun, Park, and Lee]{kwon2026}
Euijoon Kwon, Hyun-Myung Chun, Hyunggyu Park, and Jae~Sung Lee.
\newblock Nonequilibrium fluctuation--response theory in the frequency domain,
  2026.
\newblock URL \url{https://arxiv.org/abs/2605.05038v2}.
\newblock Version 2, 13 August 2026.

\bibitem[Maes et~al.(2009)Maes, Neto{\v{c}}n{\'y}, and
  Shergelashvili]{maes2009}
Christian Maes, Karel Neto{\v{c}}n{\'y}, and Bidzina~M. Shergelashvili.
\newblock On the nonequilibrium relation between potential and stationary
  distribution for driven diffusion.
\newblock \emph{Physical Review E}, 80:\penalty0 011121, 2009.
\newblock \doi{10.1103/PhysRevE.80.011121}.
\newblock URL \url{https://arxiv.org/abs/0902.3555v2}.

\bibitem[Liu and Liu(2026)]{liuliu2026}
Hongyu Liu and Zhihui Liu.
\newblock Inversions of stochastic processes from their ergodic measures of
  nonlinear {SDEs}.
\newblock \emph{Journal of Inverse and Ill-posed Problems}, 34\penalty0
  (2):\penalty0 321--332, 2026.
\newblock \doi{10.1515/jiip-2025-0098}.
\newblock URL
  \url{https://www.degruyterbrill.com/document/doi/10.1515/jiip-2025-0098/html}.

\bibitem[Frishman and Ronceray(2020)]{frishman2020}
Anna Frishman and Pierre Ronceray.
\newblock Learning force fields from stochastic trajectories.
\newblock \emph{Physical Review X}, 10:\penalty0 021009, 2020.
\newblock \doi{10.1103/PhysRevX.10.021009}.
\newblock URL \url{https://arxiv.org/abs/1809.09650v3}.
\newblock Comparison used arXiv version 3, 4 December 2019.

\bibitem[Bal and Schotland(2010)]{bal2010}
Guillaume Bal and John~C. Schotland.
\newblock Inverse scattering and acousto-optic imaging.
\newblock \emph{Physical Review Letters}, 104:\penalty0 043902, 2010.
\newblock \doi{10.1103/PhysRevLett.104.043902}.
\newblock URL \url{https://arxiv.org/abs/0910.3728v1}.

\bibitem[Bal and Uhlmann(2013)]{baluhlmann2013}
Guillaume Bal and Gunther Uhlmann.
\newblock Reconstruction of coefficients in scalar second-order elliptic
  equations from knowledge of their solutions.
\newblock \emph{Communications on Pure and Applied Mathematics}, 66\penalty0
  (10):\penalty0 1629--1652, 2013.
\newblock \doi{10.1002/cpa.21453}.
\newblock URL \url{https://arxiv.org/abs/1111.5051v1}.

\bibitem[Monard and Bal(2012)]{monard2012}
Fran{\c{c}}ois Monard and Guillaume Bal.
\newblock Inverse diffusion problems with redundant internal information.
\newblock \emph{Inverse Problems and Imaging}, 6\penalty0 (2):\penalty0
  289--313, 2012.
\newblock \doi{10.3934/ipi.2012.6.289}.
\newblock URL \url{https://arxiv.org/abs/1106.4277v2}.

\bibitem[Kuchment and Steinhauer(2015)]{kuchment2015}
Peter Kuchment and Dustin Steinhauer.
\newblock Stabilizing inverse problems by internal data. {II}: Non-local
  internal data and generic linearized uniqueness.
\newblock \emph{Analysis and Mathematical Physics}, 5\penalty0 (4):\penalty0
  391--425, 2015.
\newblock \doi{10.1007/s13324-015-0104-6}.
\newblock URL \url{https://arxiv.org/abs/1407.0763v2}.

\bibitem[Feizmohammadi et~al.(2022)Feizmohammadi, Kian, and
  Uhlmann]{feizmohammadi2022}
Ali Feizmohammadi, Yavar Kian, and Gunther Uhlmann.
\newblock An inverse problem for a quasilinear convection--diffusion equation.
\newblock \emph{Nonlinear Analysis}, 222:\penalty0 112921, 2022.
\newblock \doi{10.1016/j.na.2022.112921}.
\newblock URL \url{https://arxiv.org/abs/2111.07374v1}.

\bibitem[Briane(2018)]{briane2018}
Marc Briane.
\newblock Reconstruction of isotropic conductivities from non smooth electric
  fields.
\newblock \emph{ESAIM: Mathematical Modelling and Numerical Analysis},
  52\penalty0 (3):\penalty0 1173--1193, 2018.
\newblock \doi{10.1051/m2an/2018013}.
\newblock URL \url{https://numdam.org/articles/10.1051/m2an/2018013/}.

\bibitem[Briane and Milton(2015)]{brianemilton2015}
Marc Briane and Graeme~W. Milton.
\newblock Isotropic realizability of current fields in {$\mathbb{R}^3$}.
\newblock \emph{SIAM Journal on Applied Dynamical Systems}, 14\penalty0
  (2):\penalty0 1165--1188, 2015.
\newblock \doi{10.1137/140989121}.
\newblock URL \url{https://arxiv.org/abs/1409.7658}.

\bibitem[de~Moura and Ullrich(2021)]{lean4}
Leonardo de~Moura and Sebastian Ullrich.
\newblock The {Lean 4} theorem prover and programming language.
\newblock In \emph{Automated Deduction -- CADE 28}, volume 12699 of
  \emph{Lecture Notes in Computer Science}, pages 625--635. Springer, 2021.
\newblock \doi{10.1007/978-3-030-79876-5_37}.
\newblock URL \url{https://doi.org/10.1007/978-3-030-79876-5_37}.

\bibitem[{The mathlib Community}(2020)]{mathlib2020}
{The mathlib Community}.
\newblock The {Lean} mathematical library.
\newblock In \emph{Proceedings of the 9th ACM SIGPLAN International Conference
  on Certified Programs and Proofs}, CPP 2020, pages 367--381. Association for
  Computing Machinery, 2020.
\newblock \doi{10.1145/3372885.3373824}.
\newblock URL \url{https://doi.org/10.1145/3372885.3373824}.

\end{thebibliography}
\endgroup
\end{document}